\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=26mm,bottom=26mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,booktabs,fancyhdr,xcolor}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{coal}{HTML}{242424}
\definecolor{slate}{HTML}{494949}
\hypersetup{pdftitle={Noncomputable sum capacity of a fixed Gaussian interference network},
 pdfauthor={Mack Grenfell},
 pdfsubject={Developed and written with OpenAI Codex under Mack Grenfell's direction. No human mathematical review or peer review.},
 linkcolor=coal,citecolor=coal,urlcolor=coal}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\newtheoremstyle{paper}{8pt}{8pt}{\itshape}{}{\color{coal}\bfseries}{.}{.5em}{}
\theoremstyle{paper}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\topic}[1]{\par\medskip\noindent{\color{coal}\bfseries #1.}\enspace}
\newcommand{\E}{\mathbb E}

\newcommand{\N}{\mathcal N}
\newcommand{\C}{\mathcal C}
\newcommand{\D}{\mathcal D}
\newcommand{\err}{\mathcal E}

\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\cov}{\operatorname{Cov}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\eps}{\varepsilon}

\newcommand{\av}[1]{\overline{#1}}
\newcommand{\I}{\mathsf I}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\col}{\operatorname{col}}
\newcommand{\sgn}{\operatorname{sgn}}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{-3ex plus -1ex minus -.2ex}{1.35ex plus .2ex}{\normalfont\Large\bfseries\color{coal}}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}{-2.5ex plus -.6ex minus -.2ex}{1ex plus .2ex}{\normalfont\large\bfseries\color{coal}}}
\makeatother
\begin{document}
\thispagestyle{first}
\begingroup\setlength{\parindent}{0pt}
{\fontsize{23}{27}\selectfont\bfseries Noncomputable sum capacity of a fixed\\Gaussian interference network\par}
\vspace{9pt}
{\large Mack Grenfell\hfill{\normalsize 31 December 2026}\par}
\vspace{12pt}
\small\textbf{Abstract.}
There is a finite directed acyclic graph on which each receiver hears its
own signal, the signals of its in-neighbours and standard Gaussian noise.
Each transmitter has unit power. Approximating the sum capacity of this one
channel to arbitrary accuracy is Turing equivalent to solving the halting
problem. The proof identifies subspaces in the time coordinates of arbitrary
near-optimal codes. A quantitative estimate for Gaussian convolution bounds
the squared error of these subspaces linearly in the rate deficit. This lets
one additional receiver measure a noncomputable limit of their intersections
without imposing rate constraints on any other user.\par
\endgroup

\section{One fixed network}
Let $G$ be a finite directed graph without loops. At each use receiver $v$ observes
\[
             Y_v=X_v+\sum_{u\to v}X_u+Z_v ,
\]
where all variables are real scalars and the noises are independent standard
normals, independent across time and of all messages. The messages are
independent and uniform. Each transmitter uses only its own message, with
$\E|X_v^d|^2\le dP$ over a block of length $d$. Each receiver estimates its
own message from its output. There is no feedback, cooperation or shared
randomness. We take the supremum of the sums of rates achievable with
vanishing average probability of any error. Rates are in nats per use.

\begin{theorem}\label{main}
For $P=1$ there exists a finite acyclic $G$ for which the unrestricted sum
capacity has Turing degree $\mathbf 0'$. The conclusion also holds for
$P=1/8$ with a possibly different graph.
\end{theorem}

An oracle giving the capacity within $2^{-n}$ on request decides the halting
problem, and conversely a halting oracle computes such approximations.
Only $n$ varies. The proof gives an existence construction with a
sufficiently large finite replication count. We do not list the resulting
graph or claim a small number of users.

The role of an ordinary sum objective is important here. A special code
can realize complicated geometry in its block coordinates. To evaluate
the sum capacity we must also bound the benefit of departing from that
geometry. A bound proportional to the square root of the lost rate would
leave room for an improvement at arbitrarily small losses.

\bigskip
\noindent{\footnotesize\color{slate}\textbf{Provenance.}
Developed and written with OpenAI Codex under Mack Grenfell's direction.
This preprint has had no human mathematical review or peer review.\par}

\subsection{Earlier results}
The manuscript \cite[Theorem~1.1]{ic} in Devin O'Keefe's repository,
dated 15 December 2026, already reports a single deterministic
finite-alphabet two-user interference channel with halting-degree sum
and equal-rate capacities, even for zero error. It uses permutations of
positions in a code. Another manuscript in that collection
\cite[Theorem~1.1]{qc} reports the same degree for three capacities of
one finite quantum channel. Peng \cite{peng} obtains a uniform
approximation obstruction for a family including deterministic one-sided
interference channels. Boche, Grigorescu, Schaefer and Poor \cite{bgsp}
give noncomputable capacities for Gaussian channels with computable
continuous noise spectra.

Here the noise is white and the one-use transformation is addition along
an acyclic graph with all present coefficients equal to one. Our result
concerns average error and allows many users. We make no priority claim
for fixed-channel noncomputability in general. On the mathematical side,
compare the realization of game values reported in \cite{games} and
Duman's constructions on faces of synchronous correlations \cite{duman}.
The property we need is a uniform bound on a marked trace in terms of
\emph{squared} violations of finitely many equations. We derive it below
from the game theorem of Ji, Natarajan, Vidick, Wright and Yuen \cite{mip}.
None of the comparison manuscripts is needed as a lemma.

\subsection{A projection problem}
Write $\tau=\tr/d$ and $\|A\|_2^2=\tau(A^*A)$, using the same base
dimension $d$ for rectangular matrices and columns of blocks. Write
$\|A\|_1=\tau(|A|)$. All matrices used in the channel are real.
A partition is a list of mutually orthogonal projections summing to $I$.
A row has eight distinct labels, each assigned one member of a partition.
Every two labels of a row conflict. We can also declare conflicts across
rows. Write $e$ for the sum of $\tau(P_iP_j)=\|P_iP_j\|_2^2$ over the
unordered conflicts. Repetition means taking identical diagonal copies
of all matrices, with normalization adjusted to the new dimension.

\begin{proposition}\label{rows}
There is a finite system of $N$ rows with marked labels $\lambda,\mu$ in
distinct rows, and a real $0<r<1$ of degree $\mathbf 0'$, with these properties.
\begin{enumerate}
\item There are assignments with all ranks $d/8$, $e\to0$, and commuting
marked projections whose product has trace tending to $r/8$.
\item For any assignment, with arbitrary ranks, after repetition there
are commuting projections $L,M$ of normalized rank $1/8$ such that
\[
 \|P_\lambda-L\|_2^2+\|P_\mu-M\|_2^2\le c e,\qquad
                      \tau(LM)\le r/8+c e .
\]
The constant $c$ is independent of dimension.
\end{enumerate}
\end{proposition}

We first prove Theorem~\ref{main} from Proposition~\ref{rows}. The
construction of the rows occupies Sections~\ref{machine}--\ref{geometry}.
All implicit constants below are uniform in dimension and in the code.
They may depend on the fixed row system. Constants for one replica will
be fixed before the replication count is chosen.

\section{The graph and its rate bounds}\label{network}
Put $k=8P\in\{1,8\}$, $n=8/k$, and
\[
 C_a=\tfrac12\log(1+a),\qquad H=N(24C_k+10C_1).
\]
An ordered clique has every edge from an earlier member to a later one.
When a group hears another, all transmitters of the second have edges to
all receivers of the first. Each label has a position in $\mathbb Z/8\mathbb Z$
within its row. Table~\ref{tab} describes one replica. The two copies
indexed by $j=1,2$ are internal to it.

\begin{table}[ht]
\centering\small
\caption{Users belonging to one row. Indices $i$ run over its eight labels.
Each group in the last five lines is an ordered clique.}\label{tab}
\begin{tabular}{@{}lrl@{}}
\toprule
Users & Number & Incoming interference besides the group's own order\\
\midrule
$X_{ij}$ &16& Earlier conflicting labels in copy $j$\\
$T_{ijh}$ &112& $X_{ij}$ and earlier users sharing $i,j$ or sharing $j,h$\\
$W$ &$n$& None\\
$Y_i$ &112& $W$, $X_{i1}$ and $X_{i2}$ (14 users per label)\\
$A_i$ &$8n$& $Y_i$\\
$J_i$ &16& $Y_i$, $A_i$ and earlier $J$ users of other labels\\
$B$ &$n$& All sixteen $J$ users\\
\bottomrule
\end{tabular}
\end{table}

Use a total order on all labels for the $X$ edges. The index $h$ ranges
from 1 to 7. Order $T$ users within each row and copy first by $h$ and
then by label. Each $J_i$ has two users and all sixteen form one ordered
clique. There are no other edges. The displayed group order gives an
acyclic orientation. A replica has $(256+10n)N$ users.

\topic{Rate convention}
For a fixed deterministic code center the input vectors by translation,
which only subtracts known constants at the receivers. Use the mutual
information of each message with its own observation, divided by $d$, as
its adjusted rate. These rates are bounded by $C_P$ by revealing all
outside messages and using Gaussian maximum entropy. Fano's inequality
bounds each message rate $R$ by $(C_P+\log(2)/d)/(1-P_e)$ and hence the
adjustment is $o(1)$ along reliable sequences. We use deterministic encoders. The extension to independent private
randomization is given at the end of Section~\ref{readout}.
Write lower-case letters for adjusted rates or group sums and use group
names also for sums of transmitted vectors. Let $G_a\sim\N(0,aI)$
be independent of the inputs, $G=G_1$, and put
\[
 \I_t(X)=d^{-1}I(X;\sqrt t X+G),\quad
 \C_t(K)=\tfrac12\tau\log(I+tK).
\]
Use $\C=\C_1$ for the matrix function. Entropies $h$ of vectors are
divided by $d$ throughout.

In an ordered clique with a common outside interference $V$, reveal all
other outside messages. This can only increase each mutual information.
The differences of entropies telescope, so the sum is at most
$h(V+\sum X+G)-h(V+G)$. With $V=0$ this is $\I_1(\sum X)$, at most
$C_{aP}$ for $a$ users. In particular this applies to either copy of any
row or conflicting pair of $X$ users.

Let $R$ now denote the adjusted total in a replica, $D_v=C_1-w_v$
in row $v$, $D_\Sigma=\sum_v D_v$, and $F=\sum_{i,j}x_{ij}+\sum_i y_i$.
Two covers by disjoint cliques give
\begin{equation}\label{covers}
 R\le H-D_\Sigma,\qquad
 R\le H-9NC_k-D_\Sigma+F .
\end{equation}
First take each $X$ with its seven $T$ users, each $Y_i,A_i,J_i$
together, and $B,W$ separately. The middle clique has $16+n$ users
and bound $C_{2k+1}=C_k+C_1$. For the second cover take the fourteen
$T$ cliques at fixed shift and copy, the eight $A_i$ groups, $W$, and
all $J$ with $B$. Thus for $\eta=H-R$ we have
\[
                  0\le D_\Sigma\le\eta,\qquad 9NC_k-F\le\eta.
\]

\topic{An auxiliary deficit}
Bars average the two copies. Put $S_i=X_{i1}+X_{i2}$ and define
\begin{equation}\label{theta}
 \Delta_v=C_k-\sum_{i\in v}\bar x_i,\quad
 q_i=\I_1(S_i/\sqrt2)-\bar x_i,\quad
 \theta=\sum_v\Delta_v+\sum_i q_i .
\end{equation}
The row bounds give $\Delta_v\ge0$. As shown in \eqref{mix} below,
$q_i$ is the sum of two nonnegative numbers, the gain over
$\av{\I_1(X_{ij})}$ and the mean clean-channel loss
$\av{\I_1(X_{ij})}-\bar x_i$. The next section uses only $\theta$.
We then exploit the shared group $W$ to show $\theta=O(\eta)$.

\section{Subspaces from arbitrary input distributions}\label{stability}
For a positive definite matrix $D$ define
$\D_D(U)=d^{-1}D_{\rm KL}(\mathcal L(U)\Vert\N(0,D))$.
We will prove the following assertion before using the $Y$ rates.

\begin{lemma}\label{rigid}
There are partitions $(P_i)_{i\in v}$ in the code dimension with total
conflict loss $O(\theta)$. For each label $i$ and any projection $Q$
with $\|Q-P_i\|_2^2=O(\theta)$,
\begin{equation}\label{gauss}
             \sum_{j=1}^2\D_{I+kQ}(X_{ij}+G)=O(\theta).
\end{equation}
The same conclusions hold after repetition with independent copies of
the input vectors and repeated projections $P_i$. The comparison
projection $Q$ may mix the repeated coordinates.
\end{lemma}

\subsection{What a nearly unchanged sum tells us}
Fix one label and suppress $i$. At precision $0<t\le1$ take independent
standard normal $G_j$ and set
\[
 U_{j,t}=\sqrt t X_j+G_j,\quad R_{j,t}=\E(G_j\mid U_{j,t}),\quad
 H_t=\av{\E R_{j,t}R_{j,t}^*},\quad K=\av{\cov(X_j)}.
\]
For random vectors write $\|V\|^2=\E|V|^2/d$.
Use a circle for normalized summation of $X,G,U$ and set
$R_\circ=\E(G_\circ\mid U_\circ)$, omitting $t$ when fixed. Projection
onto $U_\circ$ gives
\[
 \rho(t)=\|(R_1+R_2)/\sqrt2-R_\circ\|^2
             =\tau(H_t-\E R_\circ R_\circ^*) .
\]
Indeed $U_\circ$ is a function of the two independent observations.
By vector I--MMSE \cite{gsv}, $\I_t'(X_j)=(1-\|R_j\|^2)/(2t)$,
since $G_j-R_j=-\sqrt t(X_j-\E(X_j\mid U_j))$. Hence
\begin{equation}\label{mix}
     \I_1(X_\circ)-\av{\I_1(X_j)}
                     =\tfrac12\int_0^1\rho(t)\,\frac{dt}{t}\ge0 .
\end{equation}

The following estimate removes the nonlinear dependence of the individual
scores on their noises. Put $F_j=R_j-H_tU_j$, $D_j=\E(F_j\mid X_j)$. Then
\begin{equation}\label{hermite}
                     \av{\|F_j-D_j\|^2}\le 2\rho(t).
\end{equation}
To see this, give the predictor of $(R_1+R_2)/\sqrt2$ both inputs and
$G_\circ$. Its squared error is at most $\rho(t)$. Expand each $R_j$
at fixed inputs in orthonormal Hermite polynomials of $G_j$. A term of
total degree $a$ projects onto the corresponding polynomial of
$G_\circ$ with multiplier $2^{-a/2}$, by conditioning the generating
function $\exp(z^*G_j-|z|^2/2)$. For $a\ge2$ the squared norm retained
from the normalized sum is at most $2^{1-a}$ of the original by
Cauchy--Schwarz. For the linear terms $B_j(X_j)G_j$ the loss is
\[
 \av{\E\|B_j\|_2^2}-\E\|(B_1+B_2)/2\|_2^2
                    \ge\tfrac12\av{\E\|B_j-H_t\|_2^2}.
\]
Here the coefficients are independent and their mean over inputs and
copies is $H_t$ because $\E R_jG_j^*=\E R_jR_j^*$. The constant part
is predicted exactly. Orthogonality gives \eqref{hermite}.

The two differences $F_j-D_j$ are independent and centered. Thus
$(D_1+D_2)/\sqrt2$ differs from $R_\circ-H_tU_\circ$ in norm by at
most $(1+\sqrt2)\sqrt{\rho(t)}$. Reveal the other input to estimate
$D_j$ and subtract its known $D$ term. The residual observation after
subtracting the other input from $U_\circ$ has the law of $U_{j,t/2}$,
independent of the revealed input jointly with $X_j$. It follows that
\[
       \|D_j-\E(D_j\mid U_{j,t/2})\|\le 3\sqrt{2\rho(t)}.
\]
This uses only the joint law with $X_j$, so we may now couple the weaker
observation to the stronger one by Gaussian degradation.

\subsection{A covariance at one precision}
The identities $\E R_{j,t}U_{j,t}^*=I$ and least squares with a common
linear predictor give $(I+tK)^{-1}\preceq H_t\preceq I$. Put
\[
 A_t=(H_t^{-1}-I)/t,\qquad
 \av{\E\cov(X_j\mid U_{j,t})}=(I-H_t)/t=A_t(I+tA_t)^{-1}.
\]
We have $0\preceq A_t\preceq K$. For $u=at$, $0<a<1$, couple
$U_u=\sqrt a\,U_t+\sqrt{1-a}\,G'$ separately for each copy, using
fresh noise. Conditional means of $R_t,U_t$ given $U_u$ are
$\sqrt a R_u$ and $(U_u-(1-a)R_u)/\sqrt a$ respectively, by
Gaussian conditioning on the combined noise and the Markov property.
Subtracting second moments of these means gives the averaged conditional
covariance of the pair
\[
 \begin{pmatrix}
 H_t-aH_u &(1-a)H_u\\
 (1-a)H_u &(1-a)(I-(1-a)H_u)/a
 \end{pmatrix}.
\]
Completing the square, the averaged residual covariance for predicting
$R_t-BU_t$ from $U_u$, for any common $B$, dominates the Schur complement
\[
                H_t-aH_u(I-(1-a)H_u)^{-1}
                       =H_t-(I+tA_u)^{-1}\succeq0.
\]
Thus $A_t$ decreases in positive semidefinite order. At $a=1/2$,
$B=H_t$ use the predictor of $D_j$ above as a competitor for $F_j$.
By \eqref{hermite} the root mean squared error averaged over copies is
at most $(\sqrt2+3\sqrt2)\sqrt{\rho(t)}$. Consequently
\begin{equation}\label{descent}
 \int_0^1\tau\big((I+tA_t)^{-1}-(I+tA_{t/2})^{-1}\big)\,\frac{dt}{t}
                                    \le64\theta .
\end{equation}

Restore label subscripts for a moment. For a row,
$K_{\rm row}=\sum_{i\in v}K_i$ has trace at most $k$ and
$\C(K_{\rm row})\ge C_k-\theta$ by the clique bound and concavity.
The nonnegative difference between the tangent to $\tfrac12\log(1+x)$
at $k$ and the function has derivative at least $1/40$ for $x\ge2k$,
for both $k=1,8$. Hence by eigenvalue monotonicity
\begin{equation}\label{tail}
       \tau((K_i-2kI)_+)\le \tau((K_{\rm row}-2kI)_+)\le40\theta.
\end{equation}

Return to one label. Let $b(t)$ run through the ordered eigenvalues of
$A_t$ and denote their average by angle brackets. They are decreasing
and locally absolutely continuous on $(0,1]$ by differentiability of
the finite-mixture integrals and the eigenvalue perturbation bound.
Integrating each scalar resolvent difference first in $z$ and interchanging
nonnegative integrals, the left side of \eqref{descent} becomes
\[
 \left\langle\int_0^1(-b'(z))\int_z^{\min(2z,1)}
                       (1+tb(z))^{-2}\,dt\,dz\right\rangle .
\]
When $b(z)\le2k$ the inner integral is at least
$\min(z,1-z)/17^2$. The mean variation above $2k$ is at most
$40\theta$ by \eqref{tail}. Thus
\[
    \left\langle\int_0^1\min(z,1-z)(-b'(z))\,dz\right\rangle=O(\theta).
\]
Fix $0<s<1/16$ and clip $A_s$ spectrally at $2k$ to obtain $B_i$.
Then $0\preceq B_i\preceq K_i$ and
\begin{align}
 |\av{\I_u(X_{ij})}-\C_u(B_i)|&=O_s(\theta)
                                  &&(u=s,1),\label{effective}\\
 \|\av{\E\cov(X_{ij}\mid U_{ij,s})}-B_i(I+sB_i)^{-1}\|_1
                          &\le40\theta .\label{post}
\end{align}
Indeed the derivative of the mean information is
$\tfrac12\langle b(t)/(1+tb(t))\rangle$. Replacing $b(t)$ by $b(s)$
costs, after integration up to either endpoint, at most
\[
 \tfrac12\left\langle\int_0^s z(-b'(z))\,dz+
                   \int_s^1(1-z)(-b'(z))\,dz\right\rangle=O_s(\theta),
\]
by the scalar Lipschitz bound. Clipping costs at most $40\theta$ in
trace norm by \eqref{tail}, also after applying $x\mapsto x/(1+sx)$.

\subsection{A side observation with correlated noise}
Let $J$ be one row or a conflicting pair. Put
\[
 E_i=1_{[k/2,2k]}(B_i),\quad L_i=(I-E_i)B_i,\quad
 l_i=\tau L_i,\quad l=\sum_{i\in J} l_i,\quad
 \omega=\sum_{i<i',\ i,i'\in J}\tau(B_iB_{i'}).
\]
We claim
\begin{equation}\label{side}
 \sum_{i\in J}\C(B_i)-\C\Big(\sum_{i\in J}B_i\Big)
                        \le O_s(\theta)+s(l+4\omega/k).
\end{equation}
The small multiplier of the last term will allow us to absorb it.

For one copy suppress $j$ and observe $Y=\sum_{i\in J}X_i+G$ and
$T_i=\sqrt s X_i+N_i$, where the $N_i$ are independent standard
Gaussians. Couple $G=\sqrt s\sum_i E_iN_i+G'$ with independent residual
noise of covariance $D=I-s\sum_i E_i\succeq I/2$. The marginal of $Y$
is unchanged. Put $M_i=\E\cov(X_i\mid T_i)$. The chain rule gives
\[
 \I_1\Big(\sum_i X_i\Big)\le\sum_i\I_s(X_i)+
 \tfrac12\tau\log\left(I+D^{-1/2}
     \Big[\sum_i(I-sE_i)M_i(I-sE_i)\Big]D^{-1/2}\right).
\]
Indeed reveal all $T_i$ and subtract $\sqrt s\sum_i E_iT_i$ from $Y$.
The signals remain conditionally independent. Gaussian maximum entropy
followed by concavity gives the displayed bound. Average over copies
and use concavity once more. By \eqref{effective}--\eqref{post}, up to
$O_s(\theta)$ the resulting upper bound equals the joint information in
$(T,Y)$ for Gaussian inputs of covariances $B_i$. For Gaussian inputs
the conditional covariance is constant and the entropy bound is exact.
The derivative of the log determinant term in each $M_i$ is bounded in
operator norm by one in the normalized trace pairing since $D\succeq I/2$.

For these Gaussian inputs take the opposite order in the chain rule.
The contribution of $Y$ is $\C(\sum_i B_i)$. With $F=\col(E_i)$
the stacked noise is $N=\sqrt s FG+N'$ where $N'$ is independent
of $G$ and the inputs, with covariance $I-sFF^*\succeq I/2$. Thus
\[
 T-\sqrt s FY=\sqrt s\,\col\Big(X_i-E_i\sum_{i'}X_{i'}\Big)+N'.
\]
Drop conditioning on $Y$ in the output entropy and apply
$\tr\log(I+A)\le\tr A$ for $A\succeq0$. The additional information,
normalized by the original dimension, is at most
\[
 s\sum_i\Big(l_i+\sum_{i'\ne i}\tau(E_i B_{i'})\Big)
                        \le s(l+4\omega/k)
\]
because $E_i\preceq2B_i/k$. Finally the averaged original information
on the left dominates $\sum_{i\in J}\bar x_i$ by the clique bound.
This sum is at least $\sum_{i\in J}\C(B_i)-O_s(\theta)$ by
\eqref{effective} and the clean-channel losses. This proves \eqref{side}.

\subsection{Orthogonality with linear loss}
For a row write $S=\sum_i B_i$ and $v=\tau((S-kI)^2)$. We have
$S\preceq128I$, $\tau S\le k$, and $\sum_i\C(B_i)\ge C_k-O_s(\theta)$.
Thus for a sufficiently large $c_s$ both the left side of \eqref{side}
and $C_k-\C(S)$ are bounded by $A=c_s\theta+s(l+4\omega/k)$.
Write $b_0=129$. Then
\[
             v\le4b_0^2 A,\qquad k-\tau S\le18A,\qquad
             \omega\le2b_0^2 A.
\]
The first two estimates follow by the tangent and the minimum magnitude
of the second derivative on $[0,128]$. For the last, if $B,D$ are positive
semidefinite of norm at most 128, set $\widehat B=B(I+B)^{-1}$ and
similarly for $D$. Factoring $I+B+D$ on the left and right gives
\[
 \C(B)+\C(D)-\C(B+D)
 =-\tfrac12\tau\log(I-\widehat B^{1/2}\widehat D\widehat B^{1/2})
 \ge \tau(BD)/(2b_0^2).
\]
Apply this successively to partial sums. Expanding $k l_i$ using
$kI=(kI-S)+S$ and $\tau(L_i^2)\le k l_i/2$ gives
\[
 k l_i/2\le\sqrt{k l_i v/2}+\sum_{i'\ne i}\tau(B_iB_{i'})
 \le k l_i/4+v/2+\sum_{i'\ne i}\tau(B_iB_{i'}).
\]
Hence $l+4\omega/k\le(16v+12\omega)/k\le88b_0^2 A/k$.
Fix $s=10^{-8}$. Absorbing this term shows
\begin{equation}\label{absorb}
 v+l+\omega+k-\tau S=O(\theta),\qquad
 \|K_i-B_i\|_1\le k-\tau S .
\end{equation}
For a conflicting pair use \eqref{side} again with the two $l_i$ now
controlled. Since $8b_0^2s/k<1$, the same determinant bound yields
$\tau(B_i B_{i'})=O(\theta)$, hence $\tau(E_iE_{i'})=O(\theta)$.

In a row put $T=\sum_i E_i$. We have
$\tau T-1\le\tau(T^2-T)=O(\theta)$ by the overlap bounds. Therefore
\[
 \sum_i\|B_i-kE_i\|_2^2=v-2\omega+2kl+k^2(\tau T-1)=O(\theta),
 \qquad \|T-I\|_2^2=O(\theta).
\]
For clarity we give the rounding argument used here and later.
For a fixed number of positive contractions, suppose the sum defect,
idempotence defects and distinct pair products all have $2$-norm at
most $\delta$. Round them to projections in order, compressing each to
the orthogonal complement of the preceding rounded ranges and thresholding
there at $1/2$. The compression costs $O(\delta)$ in $2$-norm by the
pair bounds and preceding changes. The new idempotence defect is at most
the old one plus three times that change. Thresholding costs at most
twice this defect by the scalar inequality on $[0,1]$. For the last
entry take the remaining complement and use the sum bound. This proves
$O(\delta)$ change per entry, with constants computable by the indicated
finite recursion.

Apply this to the $E_i$ with $\delta=O(\sqrt\theta)$. The partitions
$P_i$ retain conflict loss $O(\theta)$ by telescoping each product.
For any $Q$ as in Lemma~\ref{rigid}, $\|B_i-kQ\|_2^2=O(\theta)$.
The average divergence in \eqref{gauss} is
\[
 \C(kQ)+\tfrac12\tau((I+kQ)^{-1}(K_i-kQ))-\av{\I_1(X_{ij})}.
\]
Replace $K_i$ by $B_i$ and the last term by $\C(B_i)$ using
\eqref{absorb} and \eqref{effective}. The remaining tangent error is at
most $\|B_i-kQ\|_2^2/4$ by two differentiations. This also works after
repetition because normalized information and all input bounds are
unchanged. Nonnegativity of each divergence proves Lemma~\ref{rigid}.

\section{Replacing shared interference}\label{replacement}
For a vector $U$ of density $p$, write
\[
   r_D(U)=\nabla\log p(U)+D^{-1}U,\qquad J_D(U)=\|r_D(U)\|^2 .
\]
The reference matrix $D$ need not be the covariance. All the densities
in this section are finite Gaussian mixtures. On compact intervals of
positive noise variance, differentiation and integration by parts below
are justified by Gaussian tails and polynomial growth of log densities
and their spatial derivatives.

\subsection{Using the whole physical noise}
For independent $X_i$, $1\le i\le a$, let $0\preceq B_i\preceq8I$.
Set $U_i=X_i+G_u$, $Y=\sum_i X_i+G_u$, $D_i=B_i+uI$ and
$D=\sum_i B_i+uI$. Use the \emph{same} $G_u$ for every $U_i$. Then
\begin{equation}\label{full}
                 D r_D(Y)=\sum_i\E[D_i r_{D_i}(U_i)\mid Y] .
\end{equation}
Indeed $Y-U_i$ is independent of $U_i$, so the conditional mean of
its ordinary score $\nabla\log p_{U_i}(U_i)$ given $Y$ is the score of
$Y$ by convolution. Also $\E(G_u\mid Y)=-u\nabla\log p_Y(Y)$ and
$\sum_i U_i=Y+(a-1)G_u$. This proves \eqref{full} despite the
dependence between the $U_i$. For $u\ge1$, $\|D^{-1}D_i\|_{\op}\le9$,
so
\begin{equation}\label{score}
                       J_D(Y)\le81a\sum_i J_{D_i}(U_i).
\end{equation}
For fixed $B\succeq0$ we have
\begin{equation}\label{heat}
 \frac{d}{du}\D_{B+uI}(X+G_u)=-\tfrac12 J_{B+uI}(X+G_u).
\end{equation}
In fact for the two densities $p,g$ the derivative before normalization
is $\tfrac12\int[(\Delta p)\log(p/g)-(p/g)\Delta g]$, since both
satisfy the heat equation. Integrate by parts. The divergence tends
to zero as $u\to\infty$ by convexity over the Gaussian translates and
the Gaussian divergence formula. Integrating \eqref{score} therefore gives
\begin{equation}\label{kl}
 \D_{I+\sum B_i}\Big(\sum_i X_i+G\Big)
                       \le81a\sum_i\D_{I+B_i}(X_i+G).
\end{equation}
Moreover $J_{B+uI}(X+G_u)$ decreases with $u$. For $u>v$ couple
$U_u=U_v+G_{u-v}'$ by independent addition. The same two conditional
score identities yield
\[
 r_{B+uI}(U_u)=(B+uI)^{-1}(B+vI)\E[r_{B+vI}(U_v)\mid U_u].
\]
The multiplier is a contraction.

\subsection{A mixed error bound}
For independent centered $X_1,X_2,W$, a projection $Q$ and $S=X_1+X_2$,
put
\[
 D=2I+2kQ,\quad e=\D_{2I}(W+G),\quad
 b=\sum_{j=1}^2\D_{I+kQ}(X_j+G).
\]
We claim
\begin{equation}\label{compare}
 h(S+G_2)-h(S+W+G)
 \le\tfrac12\tau(D^{-1}(I-\cov W))+O(e+\sqrt{eb}).
\end{equation}
In particular the second error contains the factor $\sqrt b$.

Set $V_t=\sqrt t W+G_{2-t}$, $Y_t=S+V_t$,
$j(t)=J_{2I}(V_t)$ and $z(t)=J_D(Y_t)$ for $0\le t\le1$.
The density $p_t$ of $V_t$ satisfies
$\partial_t p_t=-t^{-1}\operatorname{div}(p_t r_{2I})$ for $t>0$,
as follows by differentiating each translate of the Gaussian. Convolving
with the law of $S$ and integrating by parts gives
\[
 \frac d{dt}\D_{2I}(V_t)=j(t)/t,\qquad
 \frac d{dt}\D_D(Y_t)=\frac1{td}\E[r_D(Y_t)\cdot r_{2I}(V_t)] .
\]
Continuity at zero follows by dominated convergence. Thus
$\int_0^1 j(t)\,dt/t=e$. For $0<t<u\le1$ couple
$V_t=\sqrt{t/u}\,V_u+G'_{2(1-t/u)}$ in law. The relative score of
$V_t$ is $\sqrt{t/u}$ times the conditional mean of that of $V_u$.
Indeed the conditional mean of the ordinary score of $V_u$ equals
$\sqrt{t/u}$ times the new ordinary score, and the Gaussian posterior
noise identity supplies the linear term. Hence $j(t)/t\le j(u)/u$,
so $j(t)\le2te$ for $t\le1/2$.

Apply \eqref{score} with noise variance $2-t$ and references
$kQ,kQ,tI$ for $X_1,X_2,\sqrt t W$. It gives
\[
 z(t)\le243\left(j(t)+\sum_{j=1}^2 J_{kQ+(2-t)I}(X_j+G_{2-t})\right).
\]
By \eqref{heat}, $\int_0^1 z(t)\,dt\le243(e+2b)$. For $t\le1/2$
the score sum is at most $4b$ by monotonicity and integration over
noise variances $[1,3/2]$. Thus $z(t)\le243(e+4b)$ there. On that
half interval integrate the bound proportional to $t^{-1/2}$, and
on the other use Cauchy--Schwarz with measure $dt/t$. This gives
\[
 |\D_D(Y_1)-\D_D(Y_0)|
 \le\int_0^1\sqrt{j(t)z(t)}\,\frac{dt}{t}
 \le\sqrt{972e(e+4b)}+\sqrt{486e(e+2b)} .
\]
The difference of the Gaussian cross-entropies is exactly the trace
term of \eqref{compare}, proving the claim.

\subsection{From the total deficit to the auxiliary deficit}
In row $v$ the common group $W_v$ has total power at most one. Therefore
\begin{equation}\label{W}
 D_v\ge C_1-\I_1(W_v)=\D_{2I}(W_v+G)+(1-\tau\cov W_v)/4 .
\end{equation}
Both summands are nonnegative. The $Y_i$ clique hears $S_i+W_v$,
so the total power including interference is at most $2k+1$.
Telescoping gives
\begin{align*}
 y_i&\le C_k+C_1-h(S_i+W_v+G)+h(G)\\
    &=C_k-\I_1(S_i/\sqrt2)+\eps_i,\qquad
 \eps_i=h(S_i+G_2)-h(S_i+W_v+G).
\end{align*}
Use \eqref{compare} with $Q=P_i$ from Lemma~\ref{rigid}.
The same covariance $\cov W_v$ occurs in every term in the row, and
\[
             \sum_{i\in v}(2I+2kP_i)^{-1}
                        =\left(4-\frac{k}{2(1+k)}\right)I .
\]
Consequently the sum of trace terms is bounded by $8D_v$ by \eqref{W}.
The remaining terms sum over the fixed system to $O(\eta+\sqrt{\eta\theta})$
by \eqref{gauss} and $\sum D_v\le\eta$. Expanding \eqref{theta} now gives
\[
 0\le\theta\le9NC_k-F+\sum_i\eps_i\le O(\eta+\sqrt{\eta\theta})
\]
by \eqref{covers}. The quadratic inequality yields $\theta=O(\eta)$,
including when $\eta=0$.

\section{Measuring a common kernel}\label{readout}
Apply Proposition~\ref{rows} to the partitions in Lemma~\ref{rigid}.
After independent repetitions of the experiment, which preserve all
adjusted rates per coordinate, we have commuting models $L,M$ with
$\tau(LM)\le r/8+O(\eta)$ and \eqref{gauss} for each model with
error $O(\eta)$. For the first-copy marked vectors put
\[
 Z=X_{\lambda1}+X_{\mu1}+G,\quad D_0=I+k(L+M),\quad
 \Delta=\cov Z-D_0.
\]
By \eqref{kl}, $\D_{D_0}(Z)=O(\eta)$. Write $Q_0$ for the projection
onto the common kernel. Set
\[
 p=\tau Q_0=\tfrac34+\tau(LM),\quad p_*=\tfrac34+r/8,\quad
 K_*=(P/p)Q_0,\quad f(p)=\tfrac p2\log(1+P/p).
\]
Consider a user with independent input $X_O$ of covariance $K_O$,
$\tau K_O\le P$, observing $X_O+Z$. The largest eigenvalue of
$(D_0+K_*)^{-1}$ is attained on $Q_0$, since $1+P/p<1+k$.
Thus $\tau((D_0+K_*)^{-1}(K_O-K_*))\le0$. Gaussian maximum entropy
for the output and the exact cross-entropy for $Z$ give
\begin{align*}
 R_O&\le \tfrac12\tau\log(D_0+K_O+\Delta)-\tfrac12\tau\log D_0
                 -\tfrac12\tau(D_0^{-1}\Delta)+O(\eta)\\
    &\le f(p)+\tfrac12\tau\big(((D_0+K_*)^{-1}-D_0^{-1})\Delta\big)+O(\eta)\\
    &\le f(p_*)+c_1\eta .
\end{align*}
The second line takes the tangent at $D_0+K_*$. The inverse difference
is a nonpositive multiple of $Q_0$ and $Q_0\Delta Q_0\succeq0$.
Finally $f$ is increasing with bounded derivative on $[3/4,1]$.

Take an integer $m>c_1$ and form $m$ disjoint replicas with just
\emph{one} new user $O$, hearing both first-copy marked users of every
replica. It has no outgoing edges. If the total replica deficit is
$\eta_{\rm tot}$, choose a replica with deficit at most
$\eta_{\rm tot}/m$. Give the final receiver the interfering messages
of all other replicas, independent of the retained experiment, and
subtract their signals. The preceding bound applies to its increased
information. The adjusted total is at most
\[
             mH+f(p_*)-(1-c_1/m)\eta_{\rm tot}.
\]
Taking reliable limits proves the upper bound.

\subsection{Achievability}
Use the approaching partitions of Proposition~\ref{rows}, identically
in every replica. Fix their dimension and repeat that block many times.
Use independent Gaussian codebooks. Each $X$ uses variance $k$ on its
label range and zero elsewhere. Each $T$ uses the range shifted by $h$ in
the same row. Within any of $W,A_i,B$, partition the eight ranges into
$n$ sets of $k$ ranges and give each user variance one on its set.
Their sum has covariance $I$ and each has power $k/8$. The $Y_i$ users
occupy every range except $i$ in pairs, two per range, with variance
$k$ each. Both $J_i$ users occupy range $i$ with variance $k$.

Each $X$ receiver projects onto its own range. If the projected
interference covariance there is $D$, the loss from $C_k/8$ is at most
$\tau(D)/2$ by $\log(1+x)\le x$. This tends to zero since
$\tau(D)$ is $k$ times a sum of conflicting overlaps. All interfering
$T$ signals at a $T$ receiver and its associated $X$ are orthogonal
to the desired range. Thus $X,T$ together approach $16C_k$ per row.

For a $Y$ pair the background on its range is variance two from $W$
and physical noise. For a $J$ pair it is also two from $A_i$ and noise,
as all $Y_i$ and earlier other-label $J$ users miss the range.
In order, the two rates can approach
\[
       \tfrac1{16}\log((2+k)/2),\qquad
       \tfrac1{16}\log((2+2k)/(2+k)).
\]
Their sum is $C_k/8$. At an $A_i$ receiver decode the interfering
$Y_i$ pairs on their separate ranges, later member first, then cancel
them. At a $B$ receiver do the same for all $J$ pairs. In both cases
the background from the receiver's own group is at most one on each
range, so these rates suffice for cancellation. Each $W,A_i,B$ group
then obtains $C_1$. The 64 pairs give $8C_k$ and the ten groups give
$10C_1$ per row. The final receiver projects onto the common kernel
across all replicas. Equal power there gives $f(p)$ with $p\to p_*$.

For precision, take a strict backoff at each positive target rate and
then reduce all input powers by a sufficiently small common fraction
using continuity. In the random ensemble the correct codewords at each
decoding step, with previously decoded words supplied correctly, see
independent repetitions of the stated Gaussian block channel. Competing
codewords of the user being decoded are independent of that output.
Threshold decoding of information density at a level between rate and
mutual information has vanishing expected error by the law of large
numbers and a union bound (the likelihood ratio has mean one under the
product law). A first-error union bound covers the finite list of steps
even when a word is decoded at several receivers. Average codebook
powers meet the constraints with probability tending to one by
concentration over repeated blocks. Hence deterministic codebooks exist.
Remove the backoff for each fixed dimension and then pass along the
approaching sequence.

The converse also covers independent private encoder randomness. For a
fixed finite block approximate each random signal in mean square by a
finite-valued conditional mean on a finite partition, preserving independence
and not increasing power. Reveal outside \emph{signals} and bound each
message information by its signal information by data processing. All the
preceding finite-input bounds apply to those signal informations. They
converge under this approximation because every output entropy is that of
a Gaussian convolution. Indeed the densities converge pointwise, are
uniformly bounded, and have a common lower bound $c\exp(-C|x|^2)$ from
uniformly positive mass of the shifts in a fixed ball. Mean square
convergence gives uniform integrability of squared norms, controlling
the entropy tails. Thus the same total bound passes to the limit.

We have proved, subject to Proposition~\ref{rows},
\begin{equation}\label{answer}
 \boxed{\displaystyle C_{\rm sum}=mN(24C_k+10C_1)+f(3/4+r/8).}
\end{equation}
The fixed integers can be hardwired. The computable function $f$ has
positive derivative $\tfrac12(\log(1+P/p)-P/(p+P))$ with a computable
positive lower bound on $[3/4,1]$ (its value at 1). It has a computable
inverse there, for example by interval subdivision with that slope
bound. This proves the asserted degree once the proposition is established.

\section{A finite system of matrix equations}\label{machine}
We turn to Proposition~\ref{rows}. All normalized traces in the remainder
refer to the indicated matrix space. We first construct a finite list of
rational noncommutative polynomial residuals $R$ in orthogonal matrices
and their transposes, with a distinguished variable $U$.

\begin{lemma}\label{reward}
For some $r\in(0,1)$ of degree $\mathbf 0'$ and some finite $c$, whenever
$U$ is a symmetric involution,
\begin{equation}\label{penalty}
               \tau((I+U)/2)\le r+c\sum_R\|R\|_2^2 .
\end{equation}
There is a sequence with $U$ a symmetric involution, all residuals
tending to zero in $2$-norm, and the left side tending to $r$.
\end{lemma}

We will store a succession of finite tests in a single system. Tests
for later indices may have arbitrarily poor constants. The machine
waits before recording each reward so that the cost of an erroneous
reward is summable.

\subsection{Tests on three orthogonal matrices}\label{tests}
Fix an enumeration of machines with halting set $K$ on positive indices.
By \cite[Theorem~12.6 and Definitions~5.9--5.11]{mip}, from index $i$
we can effectively form a finite two-player game. If $i\in K$ it has a
perfect finite-dimensional projective consistent commuting strategy.
Otherwise every finite-dimensional tensor strategy wins with probability
at most $1/2$. Expand the finite random choices of the verifier. Give
each question, tagged by player, a partition indexed by its answers.
Forbid answer products for any possible rejecting test on a question
pair of positive probability.

In the perfect strategy each measurement projection $P$ obeys
$(P\otimes I)\psi=(I\otimes P)\psi$ by consistency. Thus the vector
state on the first copy of the algebra generated by all measurements
is tracial. Move the leftmost generator to the second copy, commute
past the remaining factors and return it on the right. The probabilities
are therefore traces of products. On any full matrix summand of positive
tracial weight, every forbidden product vanishes, since its squared
$2$-norm is its overlap. Realification by the block representation of
complex scalars gives real partitions. Conversely any real partitions
yield a strategy on a maximally entangled vector with one side transposed.
In the nonhalting case the sum of all forbidden overlaps is at least
$1/2$, since it dominates rejection probability.

Represent each answer projection by $(I+V)/2$ for an orthogonal variable
$V$. Require $V=V^*$, the partition identities and the forbidden
products. In a nonhalting instance at least one equation has $2$-norm
error at least an effectively computable positive rational. Indeed
replace $V$ by $\sgn((V+V^*)/2)$, with sign positive at zero. This
costs at most $\|V-V^*\|_2$ by the scalar inequality on the unit circle.
Round each resulting family by the procedure after \eqref{absorb}.
With maximum initial residual $\delta$, each final forbidden product
has norm at most $C_i\delta$ by telescoping, with an integer $C_i$
obtained by summing the indicated bounds. With $h$ forbidden products
we must have $hC_i^2\delta^2\ge1/2$. One may use $1+h$ in the denominator
of the resulting gap estimate to cover empty lists.

\topic{Short sums}
The following conversion also applies to the final fixed system.
Clear denominators, repeat signed words to implement integer coefficients,
double each sum and pad by cancelling pairs to a power of two of size
at least two. Group the leaves in pairs. Given pairs $A,B$ and $C,D$,
introduce a pair $V,W$ with
\[
                      A+B+C+D-2V-2W=0.
\]
Require the root pair to sum to zero. Each equation can be padded to
eight terms. The pair mean is the average of the two child means.
Every real contraction, repeated twice, is the mean of two orthogonal
matrices. In a singular value decomposition replace each doubled
singular value by opposite plane rotations with that cosine and
restore the two orthogonal factors. Doubling all previous matrices at
each node therefore realizes the internal equations exactly. The root
residual is a fixed nonzero multiple of the original sum. Conversely
expanding the tree gives a computable linear error bound by the maximum
new residual, whether or not internal equations are exact.

Every orthogonal matrix is the product of two symmetric involutions,
by decomposition into lines and rotation planes. Any finite list of
such involutions $D_1,\ldots,D_b$ can be represented simultaneously,
up to repetition, by words in three letters. Take $b$ cyclic slots of
two copies each, let $A$ shift slots forward, put $B=\diag(D_j,I)$
in slot $j$ and let $T$ swap the copies only in slot 1. Then with
$B_j=A^{-(j-1)}BA^{j-1}$ the word
\[
            \prod_{h=0}^{b-1} A^h(B_jTB_j^*T^*)A^{-h}
\]
repeats $D_j$ everywhere. Arbitrary orthogonal substitutions still give
orthogonal words. Applying this after the sum conversion gives for
each $i$ a list of $L_i$ tests
\begin{equation}\label{eight}
                      R=\sum_{h=1}^8\eps_h w_h=0,\qquad \eps_h=\pm1,
\end{equation}
on $A,B,T$, and a computable rational $\sigma_i>0$. For $i\in K$
there is an exact solution. For $i\notin K$ some test has norm at
least $\sigma_i$ in every dimension. Include a trivial cancelling test
if necessary. Let $u_i$ be the maximum word length.

\subsection{A finite program and its matrix clock}
A deterministic finite control with finitely many stacks generates these
lists successively. This model can simulate a tape by two stacks and
a current symbol. It generates a list in full before issuing verification
commands. Eight accumulators can each be reset to $I$, left multiplied
by a letter or its transpose, or left unchanged. Reset and evaluate
each word from right to left and issue a check of the signed sum.
The command alphabet is finite. Let $a_i$ start the verification
interval of length $\ell_i\ge1$, including idle steps and padding
specified below. After it the program waits and issues a single output
at time $r_i$, with
\begin{equation}\label{delay}
             r_i-a_i\ge100(\ell_i+i+1),\qquad r_{i+1}\ge r_i+2 .
\end{equation}
One extra stack can count verification steps as they occur. The wait
can then be implemented by fixed loops. The entire interval
$[a_i,r_i)$ carries a bit unchanged, with a free loading step before
$a_i$. Neither the bit nor any matrices affect control flow. In
particular all $r_i$ are computable without deciding membership.

Use one register for the control, encoded by distinct rationals in
$[0,1]$, and one per stack. Encode a stack by
$\sum_{h\ge1}d_h b^{-h}$ with top digit first, positive even digits
and base $b$ larger than the largest digit plus two. The empty singleton
$\{0\}$ and top intervals $[d/b,(d+1)/b]$ are separated. On each
branch $a$ specified by control and tops, each register update
$F_{a,l}$ is rational affine, since pushes and pops are $(d+x)/b$
and $bx-d$. Denote the actual scalar registers and branch by
$c_l(t),a(t)$. The initial data are rational.

For a large integer $q$ to be chosen, first impose exact structure.
Take a partition $L_1,\ldots,L_q$ of equal ranks and a projection $Z$
of trace $1-1/q$. Take partial isometries $R_j$ from $L_j$ onto
$I-Z$, so $\mathcal R=\col(R_j)$ is an isometry. Start with $W_0=Z$
and form $W_{t+1}$ by applying $\mathcal R$ to each block of $W_t$.
Operators acting on columns are repeated diagonally. Then
$\|W_t\|_2^2=1-1/q$ and for every matrix or column $B$,
\begin{equation}\label{discount}
               \|B\|_2^2=\sum_{t\ge0}q^{-t}\|BW_t\|_2^2 .
\end{equation}
Indeed $\mathcal T(X)=q^{-1}\sum_j R_j X R_j^*$ satisfies
$\mathcal T(I)=I-Z$ and $\tau(\mathcal T(X))=\tau(X)/q$.
Expand $I=\sum_{t\ge0}\mathcal T^t(Z)$, whose positive remainder
has trace tending to zero, and pair with $B^*B$.

Take an exact partition $(P_a^0,P_a^1)_a$ by branch and bit.
Write $P_a=P_a^0+P_a^1$, $D=\sum_a P_a^1$ and
$P_{\rm out}=\sum_{a\ {\rm output}}P_a^1$.
Use symmetric contractions $C_l$ for registers and $H_{a,l}$ for
interval witnesses. For a tested interval with midpoint $m_{a,l}$
and half-width $s_{a,l}$ include the following residuals, over all
applicable indices:
\begin{align*}
 &(C_l-c_l(0)I)Z,\qquad
 P_a C_l-(m_{a,l}I+s_{a,l}H_{a,l})P_a,\\
 &C_lR_j-R_j\sum_a F_{a,l}(C)P_a,\qquad
 DR_jP_a-R_jP_a^1\quad\text{on carry branches}.
\end{align*}
The transition residual is imposed for every register and $j$, independently
of carry. For every verification branch put $K_{a,j}=R_jP_a^1$.
Use orthogonal matrices for the three letters and eight accumulators $V_h$.
Include $G K_{a,j}-K_{a,j}G$ for all six signed-direction letters
$G\in\{A,B,T,A^*,B^*,T^*\}$. For each accumulator include
\[
 V_h K_{a,j}-K_{a,j}F_h,\qquad
 F_h=\begin{cases}
 I&\text{reset},\\
 GV_h&\text{multiply by }G,\\
 V_h&\text{unchanged}.
 \end{cases}
\]
At a check include also $K_{a,j}\sum_h\eps_h V_h$. Idle verification
steps preserve all accumulators. During the subsequent wait only the
bit and deterministic computation must propagate. Let $\err$ be the
sum of squared $2$-norms of all listed residuals.

\subsection{Active paths for a nonhalting index}\label{path}
Follow just the known verification branches for index $i$, without
assuming that the registers are accurate. Starting with $S_0=I$, form
$S_{m+1}=K_a S_m$ by applying $K_a=\col(K_{a,j})$ on each block.
Write $S=S_\ell$ for $\ell=\ell_i$. These are contractions since
$K_a^*K_a=P_a^1$. Set
\[
              e_0=q^{\ell/2}\sqrt{\err},\qquad
              M=4(\ell+1)^2e_0 .
\]
A single step's residual column applied to $S_m$ costs at most $e_0$
in $2$-norm, since it is repeated $q^m$ times and right multiplication
by a contraction does not increase Frobenius norm. Telescoping gives
$\|GS_m-S_mG\|_2\le me_0$. After a reset
$\|V_hS_{m+1}-S_{m+1}\|_2\le e_0$. A multiplication replacing the
intended word $w$ by $Gw$ increases the error by at most $(m+1)e_0$:
replace $V_h K_a S_m$ by $K_a G V_h S_m$, then by $K_a G S_m w$,
then by $K_a S_m Gw$. An idle step costs at most $e_0$. Thus each
accumulator error before a check is at most $(\ell+1)^2 e_0$.
Use the check residual and compose with all later contractions to get
\begin{equation}\label{onpath}
              \|SR\|_2\le10M,\qquad \|GS-SG\|_2\le M
\end{equation}
for every test and letter. Here $R$ is evaluated on the input space.

We detail why a nonzero $S$ of large norm would contradict the
finite-dimensional gap. Let $D_0=|S|$, $\alpha=M/\|S\|_2$. Then
$\|D_0R\|_2\le10M$ and $\|[D_0,G]\|_2\le2M$. For the latter use the
symmetric matrix with off-diagonal blocks $S,S^*$ and the block
diagonal input and output copies of $G$. Both commutator blocks are
bounded by \eqref{onpath}, using the adjoint as well. Taking absolute
value cannot increase Frobenius commutator norm, by diagonalizing the
symmetric matrix and using $||x|-|y||\le|x-y|$. Its input block
after taking absolute value is $D_0$.

For $P_t=1_{[t,\infty)}(D_0^2)$, integrate over $t>0$:
\begin{align*}
 \int\tau(P_t)\,dt&=\|S\|_2^2,\qquad
 \int\|P_tR\|_2^2\,dt=\|D_0R\|_2^2,\\
 \int\|[P_t,G]\|_2^2\,dt&\le2\|D_0\|_2\|[D_0,G]\|_2 .
\end{align*}
Indeed the last integral in an eigenbasis is
$d^{-1}\sum_{j,h}|d_j^2-d_h^2||G_{jh}|^2$ for eigenvalues $d_j$.
Factor the difference and use Cauchy--Schwarz and orthogonality.
Thus for some nonzero $P=P_t$ the sum of the squared test and six
commutator bounds on the left, divided by $\tau(P)$, is at most
$\beta^2=100L_i\alpha^2+24\alpha$.

In the range of $P$ complete each compression $PGP$ by a polar factor,
taking adjoints consistently. In the norm normalized by $\tr P$ this
costs at most $\beta$, since $(1-x)^2\le1-x^2$ for each singular
value $0\le x\le1$ and $\|(I-P)GP\|_2^2\le\beta^2\tau(P)$.
Viewed as maps from the range into the full space, the replacements
therefore differ from $GP$ by at most $2\beta$ in this normalization.
Telescoping from the right along a word costs at most $2u_i\beta$.
Compressing the original test costs at most $\beta$ in residual norm
by the bound on $PR$. The new tests thus have norm at most
$(1+16u_i)\beta$.

Choose a computable rational $\alpha_i>0$ so small that
\[
       (1+16u_i)^2(100L_i\alpha_i^2+24\alpha_i)<\sigma_i^2.
\]
For $i\notin K$ we must have $\alpha>\alpha_i$. Including the trivial
case $S=0$, this proves
\begin{equation}\label{active}
          \|S\|_2^2\le16\alpha_i^{-2}(\ell_i+1)^4q^{\ell_i}\err.
\end{equation}
Before verification, compute enough idle verification steps to ensure
$16\alpha_i^{-2}\le2^{\ell_i}$. This completes the program specification.
The padding depends only on the finite test list and its computable
gap bound, independently of $q$.

\subsection{Charging all false rewards}
Let $e_t^2$ now be the sum of squared norms of all residuals applied
on the right to $W_t$, and put
\[
 z_t^2=\sum_l\|(C_l-c_l(t)I)W_t\|_2^2,\qquad
 u_t=\|(I-P_{a(t)})W_t\|_2 .
\]
Here $u_t$ denotes a branch error, distinct from the word length in
Section~\ref{tests}. By \eqref{discount}, $\sum_t q^{-t}e_t^2=\err$.
For a constant $A_0\ge1$ depending only on the finite program,
\[
 z_0\le\sqrt{\err},\qquad
 u_t\le A_0(z_t+e_t),\qquad z_{t+1}\le A_0(z_t+e_t).
\]
For a wrong branch some tested interval has a fixed positive separation
from the true value. Apply the interval residual to $W_t$ and replace
$C_lW_t$ by $c_l(t)W_t$. Inverting the separated shifted witness on
the left bounds $\|P_aW_t\|_2$ by $(z_t+e_t)$ divided by this separation.
Sum over wrong branches. For the transition use the stacked residuals
and the isometry $\mathcal R$. Replacing all updates by the correct
affine map costs a fixed multiple of $u_t$ since the maps are uniformly
bounded on contractions. Replacing its arguments by the true scalars
costs a fixed multiple of $z_t$. Stacking over $j$ introduces no
$q$ factor, by isometry.

Choose $q\ge\max(4,4A_0^2)$ integral. In the recursion for
$q^{-t/2}z_t$ the multiplier is at most $1/2$. Summing the geometric
convolution in $\ell^2$ gives
\begin{equation}\label{errors}
          \sum_t q^{-t}(e_t^2+u_t^2+z_t^2)\le C_0\err .
\end{equation}
For example the weighted $\ell^2$ norm of $z$ is at most $3\sqrt{\err}$.
On $[a_i,r_i)$ the carry residual gives
$\|DW_{t+1}-K_{a(t)}DW_t\|_2\le e_t+u_t$, since $K_aD=K_a$ and
discarding the wrong branches costs at most $u_t$. Iteration yields
\[
 \|P_{\rm out}W_{r_i}\|_2\le\|S^{(i)}W_{a_i}\|_2+
                              \sum_{t=a_i}^{r_i-1}(e_t+u_t),
\]
where $S^{(i)}$ is the verification column and subsequent wait
columns are contractions. For $i\notin K$, \eqref{discount},
\eqref{active} and \eqref{delay} give
\[
 \sum_{i\notin K}q^{-r_i}\|S^{(i)}W_{a_i}\|_2^2
 \le\err\sum_{i\ge1}2^{\ell_i}(\ell_i+1)^4
                    q^{\ell_i-(r_i-a_i)}\le\err .
\]
The last inequality uses $(\ell+1)^4\le2^{4\ell}$. The weighted
sum of the squared accumulated errors is at most $2C_0\err$ by
\eqref{errors} and convolution with $(q^{-j/2})_{j\ge1}$, of sum
at most one. At non-output times $\|P_{\rm out}W_t\|_2\le u_t$.
At true outputs use $\|W_t\|_2^2=1-1/q$. Squaring with a factor two
and applying \eqref{discount} proves
\begin{equation}\label{machinebound}
 \tau(P_{\rm out})\le r+(2+5C_0)\err,\qquad
                 r=(1-1/q)\sum_{i\in K}q^{-r_i}.
\end{equation}
This number lies strictly between zero and one. Its tail after each
possible digit is at most a third of that digit. Thus an approximation
oracle decides each bit in turn by subtracting earlier digits. Conversely
a halting oracle computes partial sums with geometric tail bounds.

\subsection{Finite realizations and structural repair}
For a horizon $h$ give levels $0\le t<h$ dimensions $(q-1)q^{h-t}M_0$
and the tail dimension $qM_0$, total $q^{h+1}M_0$. Take $Z$ to be
level zero. Split every level and tail into $q$ equal slices, using
the union of the $j$th slices for $L_j$. Map each such slice onto the
next level by $R_j$, with the last level's slice and tail slice together
mapped onto the tail. Use correct scalar register and branch data on
the levels, choosing scalar interval witnesses. Load bit one precisely
for indices in $K$ and keep it through their outputs. On each active
verification interval take an exact table from Section~\ref{tests}
and evolve the accumulators as prescribed. Take $M_0$ divisible by all
table dimensions needed for this horizon, including any partial interval.
Use identical repeated $M_0$ blocks on each level and slice maps
preserving those blocks. Thus every full transition is exact. Tail
data may be arbitrary of the specified structural kinds. Only the last
level and tail, of total relative size $q^{1-h}$, can contribute errors.
Hence $\err\to0$ and $\tau(P_{\rm out})\to r$. This existence argument
does not compute the finitely many true bits.

Finally represent any symmetric contraction by $(V+V^*)/2$ using
an orthogonal variable, possible after doubling by opposite rotations
on each doubled eigenspace. Use $(2I+V+V^*)/4$ for each raw projection,
and $R_j=V_j L_j$ with fresh orthogonal $V_j$. Add residuals for
idempotence, partition sums and pair products, and
$V_j L_j V_j^*-(I-Z)$. Add $U-U^*$ and
$(I+U)/2-P_{\rm out}$, using the raw output sum. All are rational
polynomials. Let $\delta^2$ denote the total squared error including
the program on raw data.

Repeat $q$ times to ensure divisibility. Round the two partitions as
after \eqref{absorb} and threshold $Z$, all at cost $O(\delta)$ in
$2$-norm. Since projections satisfy
$|\tau P-\tau Q|\le\|P-Q\|_2^2$, every rounded $L_j$ has trace
$1-\tau Z+O(\delta^2)$ by the range residuals. Summing gives
$\tau L_j=1/q+O(\delta^2)$. Transfer dimensions among the $L_j$ and
adjust $Z$ to the required ranks at further cost $O(\delta)$.
Two equal-rank projections at distance $\xi$ in $2$-norm are
conjugate by an orthogonal matrix within $2\xi$ of $I$ in that norm:
rotate on the principal angle planes, using $1-\cos x\le\sin^2 x$ for
$0\le x\le\pi/2$. Apply these rotations to the ranges of $V_jL_j$.
The repaired structure is exact and all program errors have squared
sum $O(\delta^2)$ by telescoping fixed bounded products. When $U$ is
a symmetric involution its projection differs from the repaired output
projection by $O(\delta)$ in $2$-norm, hence by $O(\delta^2)$ in
trace. Equation~\eqref{machinebound} proves \eqref{penalty}. The exact
structures above extend to orthogonal variables and we can take
$U=2P_{\rm out}-I$. This proves Lemma~\ref{reward}.

\section{Encoding the equations by orthogonality}\label{geometry}
We prove Proposition~\ref{rows}. Every auxiliary requirement below
uses only conflicts across fresh rows. Write $A\simeq B$ for distance
$O(\sqrt e)$ in $2$-norm. This relation survives finite sums and
products of bounded matrices. Equate two sums of row entries by forbidding
both opposite memberships. This gives $\simeq$ since for projections
$\|P-Q\|_2^2=\tau(P(I-Q))+\tau((I-P)Q)$.

\topic{Signs and ranks}
To impose anticommutation of two reflections $D,E$ represented by
positive and negative memberships, use the magic square
\[
 \begin{pmatrix}D&H&M\\ K&E&N\\ R&S&T\end{pmatrix}.
\]
Each row and column is a separate partition with two labels per sign
tuple of product $+1$, except the last column of product $-1$.
Identify repeated signs by opposite memberships. Within a context
the signs commute and have the stated product. Consequently
$(DK)(HE)\simeq RS\simeq T\simeq-MN\simeq-(DH)(KE)$, so
$KH\simeq-HK$. Using $RS\simeq SR$ and the commutations of each
of $D,E$ with $H,K$ now gives $DE\simeq-ED$.
Conversely exact anticommuting $D,E$ act as the diagonal and exchange
signs on a real two-dimensional factor by identifying the eigenspaces
of $D$ via $E$. Use another such pair $H,K$ on a second factor.
Set $M=DH,N=KE,R=DK,S=HE,T=RS$. In each context the first two
signs and their product are traceless, giving four equal sectors.
Split each in half in dimension divisible by eight.

For each main row used below and each four-element subset require
its sign to anticommute with a fresh sign by this construction.
The positive projection is thus conjugate up to $\simeq$ to its
complement, so its trace is $1/2+O(e)$ by the projection rank
inequality. Exchanging one entry at a time gives trace $1/8+O(e)$
for every main entry. Repeat eight times and transfer dimensions
within each main partition to obtain exact eighth ranks at cost
$O(\sqrt e)$. All conflict products remain $O(\sqrt e)$ in norm.
Context rows need no rank tests of their own. Conversely every
equal-rank main row admits the exact extensions just described.

\topic{Graphs of maps}
Use a reference main partition as eight equal coordinate axes.
A line on axes $i,j$ is represented by a main row containing it, its
two-axis complement and copies of the other six axes. In a second
main row copy the first two entries, allowing the remaining six to
vary. Require the sign positive on the line and three of these six,
negative on the remaining entries, to anticommute with a coordinate
sign positive on four axes including $i$ but excluding $j$.
In both rows the sum of the two entries is within $\simeq$ of the
two-axis projection. Align these sums by the principal angle rotations
above. On those axes the second sign has diagonal blocks $\simeq0$
and off-diagonal blocks $B,B^*$ with $B^*B\simeq I$ by squaring.
A polar completion gives an orthogonal $V\simeq B$ since
$|x-1|\le|x^2-1|$ for $x\ge0$. Thus the line is within $\simeq$
of the graph $(x,Vx)$ and its complement of $(x,-Vx)$, taking $B$
as the lower block. Normalizing by one axis changes squared bounds
by a factor eight. Conversely any such graph works by pairing the
remaining positive and negative axes and using the identity and
negative identity graphs on each pair in the second row.

\topic{Composition}
On three distinct axes impose $T=WV$ for lines $V:i\to j$,
$W:j\to h$, $T:i\to h$. Take a fresh main entry as witness,
forbidding its overlaps with unused axes and the three complementary
lines. Complete every witness row arbitrarily. Writing an isometry
onto the witness in block rows $Z_a$, the unused blocks are $\simeq0$
and
\[
 Z_j\simeq VZ_i,\qquad Z_h\simeq WZ_j,\qquad Z_h\simeq TZ_i .
\]
Indeed each squared complementary overlap for the model line equals
half the squared norm of the corresponding difference. Thus
$3Z_i^*Z_i\simeq I$ and polar completion gives $WV\simeq T$.
Conversely use the column $(I,V,WV)/\sqrt3$.

Choose lines from the first axis to the others as identifications,
reading them backwards for inverses. Force the remaining identity
lines by composition. In the decoded coordinates they are identities
up to $\simeq$. Give every symbol a line for every ordered unequal
pair and impose consistency by composing on either side with identities.
These pairs are connected by changing one endpoint at a time without
collision, so all copies agree to $\simeq$. This implements products,
transposes by reversal, and negatives by complementary lines.

\topic{Sums and the two marks}
Convert Lemma~\ref{reward}'s equations to eight-term sums by
Section~\ref{tests}. For a signed list $U_1,\ldots,U_8$ absorb signs
into the maps. Require a witness orthogonal to the complements of
the graphs of $U_jU_1^*$ on axes $1,j$ for $j>1$. As above,
$Z_j\simeq U_jU_1^*Z_1$ and $8Z_1^*Z_1\simeq I$, so the column is
within $\simeq$ of $(U_jV_0/\sqrt8)_j$ for a common orthogonal $V_0$.
Forbid its overlap with a separate diagonal witness obtained using
identities. Their column inner product then gives $\sum_j U_j\simeq0$.
Conversely the exact tuple columns have this overlap tending to zero
whenever the sum residual tends to zero.

Mark the separate identity and $U$ lines on axes 1 and 2.
All decoded residuals are $\simeq0$ by the finite constructions.
Replace decoded $U$ by the sign of its symmetric part using the
$U-U^*$ residual, retaining these estimates. The resulting graph
projections $L,M$ commute since they coincide over the positive
eigenspace and are orthogonal over the negative one. They are within
$\simeq$ of the original marks and
\[
             \tau(LM)=\tfrac18\tau_{\rm axis}((I+U)/2)
                            \le r/8+O(e)
\]
by Lemma~\ref{reward}. Conversely its approaching assignments give
exact graph lines and composition witnesses. Use the sum trees with
exact internal averages, so only terminal sum tests can have vanishing
nonzero error. All ranks are exact and the marked overlap tends to
$r/8$. This proves Proposition~\ref{rows}, and \eqref{answer}
completes the proof of Theorem~\ref{main}.

\end{document}